\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Finite Quotients Identify the Modular Group and Its Cousins},
  pdfauthor={Dave Goel}
}

\providecommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{corollaryB}{Corollary B}
\numberwithin{equation}{section}

\title[Finite quotients identify the modular group]{Finite Quotients Identify the~Modular~Group~and~Its~Cousins}
\author{Dave Goel}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25338509}{December 17, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/PKTFI.RNVWZ}{mathpreprints.org/PKTFI.RNVWZ}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove that every finitely generated non-cocompact Fuchsian group, for example the modular group \(\mathrm{PSL}(2,\mathbb{Z})\), is determined by its finite quotients: any finitely generated, residually finite group with the same finite quotients is isomorphic to it. Bridson, Conder, and Reid proved this in 2016 for non-elementary groups, under the assumption that the competing group is a lattice in a connected Lie group. More generally, we prove the same statement for every free product \(F_r * G_1 * \cdots * G_k\) of a free group of finite rank and finitely many finite groups. We do not assume that the competing group is finitely presented or subgroup separable. For virtually free groups in general the statement is false, by examples of Baumslag. The proof uses the theorem that free groups are determined by their finite quotients, which the author proved in an earlier paper, to show that the competing group is virtually free. It then compares the finite subgroups of the two profinite completions.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.8}{6.6}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_profinite-rigidity-free-products-fuchsian-groups/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-17, 21:56 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25338509}{doi:10.5281/zenodo.25338509} (latest \href{https://doi.org/10.5281/zenodo.25338508}{25338508}) $\cdot$ \href{https://github.com/david44hello/paper_profinite-rigidity-free-products-fuchsian-groups/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.04543}{Hexagon 2612.04543}
\item \textbf{2026-12-23, 16:00 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25571920}{doi:10.5281/zenodo.25571920} $\cdot$ \href{https://github.com/david44hello/paper_profinite-rigidity-free-products-fuchsian-groups/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_profinite-rigidity-free-products-fuchsian-groups/tree/v1/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). All 17 checked statements (the finite-index kernel surjection, index, conjugacy-triviality, freeness, rank formula, residual finiteness, and elementary-case classification of~Section~2 and~Lemma~2.1, Theorem~1.1 for ranks~0 and~1, Proposition~2.2 (covering Theorem~A for kernel rank 0 or 1, including finite groups and the infinite dihedral group), factor injectivity and all three parts of~Proposition~4.2 in the profinite completion, Step~2 of the proof of~Theorem~A, and the free-product presentation step of~Corollary~B) are proved unconditionally using only Lean's three standard axioms. Full~Theorem~A for kernel rank at least~2, Corollary~B, Theorem~1.1 for rank at least~2, Propositions~2.3 and~3.1, Lemma~4.1, Stallings' ends theorem, and Bass--Serre theory are not formalized as stated.}
}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

For a finitely generated group \(\Gamma\), let \(\mathcal{C}(\Gamma)\) be the set of isomorphism classes of finite quotients of \(\Gamma\), and let \(\widehat{\Gamma}\) be its profinite completion. A finitely generated, residually finite group \(\Gamma\) is \emph{profinitely rigid in the absolute sense} if every finitely generated, residually finite group \(\Lambda\) with \(\mathcal{C}(\Lambda) = \mathcal{C}(\Gamma)\) (equivalently, \(\widehat{\Lambda} \cong \widehat{\Gamma}\)) is isomorphic to \(\Gamma\).

Remeslennikov asked in 1976 whether free groups have this property \cite[Problem~5.48]{Kou26}. The answer is yes.

\begin{theorem}[{\cite[Theorem~A]{Goe26}}]\label{thm:free}
Let \(G\) be a finitely generated, residually finite group with \(\mathcal{C}(G) = \mathcal{C}(F_r)\), where \(F_r\) is a free group of finite rank \(r\). Then \(G \cong F_r\).
\end{theorem}

Virtually free groups need not have this property: Baumslag \cite{Bau74} found non-isomorphic virtually cyclic groups with the same finite quotients, and Grunewald and Zalesskii \cite{GZ11} gave further examples. It is therefore natural to ask which virtually free groups are determined by their finite quotients.

Bridson, Conder, and Reid studied the corresponding question for Fuchsian groups; the finitely generated non-cocompact ones are virtually free. They proved that a finitely generated, non-elementary Fuchsian group is determined by its finite quotients among the lattices in connected Lie groups \cite[Theorem~1.1]{BCR16}. They also wrote that the question for free groups ``remains out of reach for the moment, as does the broader question of whether every Fuchsian group is distinguished from other finitely-generated, residually finite groups by its set of finite quotients'' \cite[Section~1]{BCR16}. Certain cocompact triangle groups were later shown to be profinitely rigid in the absolute sense \cite{BMRS21}. We answer the question for all finitely generated non-cocompact Fuchsian groups. These groups are free products of cyclic groups, and our main theorem allows arbitrary finite factors.

\begin{theoremA}\label{thm:A}
Let \(\Gamma = F_r * G_1 * \cdots * G_k\), where \(F_r\) is a free group of finite rank \(r \ge 0\) and \(G_1, \dots, G_k\) (\(k \ge 0\)) are arbitrary finite groups. Let \(\Lambda\) be any finitely generated, residually finite group such that \(\mathcal{C}(\Lambda) = \mathcal{C}(\Gamma)\) (equivalently, \(\widehat{\Lambda} \cong \widehat{\Gamma}\)). Then \(\Lambda \cong \Gamma\).
\end{theoremA}

\begin{corollaryB}\label{cor:B}
Every finitely generated non-cocompact Fuchsian group (in particular, every non-uniform lattice in \(\mathrm{PSL}(2,\mathbb{R})\)) is profinitely rigid in the absolute sense.
\end{corollaryB}

For example, the modular group \(\mathrm{PSL}(2, \mathbb{Z}) \cong C_2 * C_3\) is determined by its finite quotients among all finitely generated, residually finite groups. No finite presentation, subgroup separability (LERF), goodness, or cohomological dimension hypothesis is imposed on the competing group \(\Lambda\).

\textbf{Relation to earlier work.} When \(\Lambda\) is also assumed to be virtually free, the conclusion of \hyperref[thm:A]{Theorem~A} was known. Grunewald and Zalesskii proved it for a free product of two finite groups \cite[Theorem~4.1]{GZ11}. For any number of factors it follows from a theorem of de Bessa, Porto, and Zalesskii \cite[Theorem~1.3]{BPZ23}, which computes the genus of a free product within a class of accessible groups that contains all finitely generated virtually free groups. The new point is that \(\Lambda\) is an arbitrary finitely generated, residually finite group. Theorem~\ref{thm:free} makes this possible.

\textbf{Structure of the proof.} In Section~\ref{sec:kernel} we use the epimorphism \(\psi : \Gamma \to G_1 \times \cdots \times G_k\), whose kernel \(F\) is free of finite index and of an explicit rank \(n\). We settle the cases \(n \in \{0, 1\}\) directly. For \(n \ge 2\), the subgroup \(H\) of \(\Lambda\) that corresponds to \(F\) has the same finite quotients as a free group of rank \(n\). By Theorem~\ref{thm:free} it is free, so \(\Lambda\) is virtually free.

In Section~\ref{sec:graph} we write \(\Lambda\) as the fundamental group of a reduced finite graph of finite groups. This is a theorem of Karrass, Pietrowski, and Solitar \cite[Theorem~1]{KPS73}; we include a proof from Stallings' ends theorem \cite{S68,S71}.

In Section~\ref{sec:proofs} we study the finite subgroups of \(\widehat{\Gamma}\). Every nontrivial finite subgroup lies in a unique conjugate of a unique factor \(G_j\), and the factors are malnormal. This forces every edge group of the graph for \(\Lambda\) to be trivial. Hence \(\Lambda\) is a free product of a free group and finite groups, and its free rank and its finite factors can be read off from \(\widehat{\Gamma}\). Once \(\Lambda\) is known to be virtually free, one could also finish with \cite[Theorem~1.3]{BPZ23}; we give a direct proof, whose only input from the theory of profinite trees is the theorem on finite subgroups quoted as \cite[Theorem~2.18]{BCR16}.

\textbf{Conventions.} For a graph of groups \((\mathcal{G}, Y)\) with maximal spanning tree \(T_0 \subseteq Y\), each oriented edge \(e\) from \(u = \alpha(e)\) to \(v = \omega(e)\) has injective attaching maps \(i_0 : G_e \hookrightarrow G_u\) and \(i_1 : G_e \hookrightarrow G_v\) and an edge letter \(t_e\) (with \(t_e = 1\) for \(e \in E(T_0)\)) satisfying \(t_e i_0(a) t_e^{-1} = i_1(a)\) for all \(a \in G_e\). We write \(K \le_f G\) and \(K \triangleleft_f G\) for subgroups and normal subgroups of finite index, \(\triangleleft_o\) for open normal subgroups, and \(C_m\) for the cyclic group of order \(m\).

We use the following \emph{Kurosh tree decomposition}. A group acting without inversions on a tree with trivial edge stabilizers is the free product of representatives of its vertex stabilizers and a free group \cite[Chapter I, Section~5]{Ser80}. More precisely, lift a maximal subtree of the quotient graph to a subtree \(\widetilde{T}\) of the tree, and take the stabilizers of the vertices of \(\widetilde{T}\). Lift each remaining edge of the quotient graph to an edge that starts in \(\widetilde{T}\), and take an element of the group, called a \emph{transporter}, that carries a vertex of \(\widetilde{T}\) to the end of this edge. The transporters freely generate the free group, and the whole group is the free product of this free group and the chosen stabilizers.

\section{The normal free subgroup and virtual freeness}\label{sec:kernel}

Let \(\Gamma = F_r * G_1 * \cdots * G_k\) (\(r \ge 0\), \(k \ge 0\), each \(G_j\) finite), and let \(\Lambda\) be a finitely generated, residually finite group with \(\mathcal{C}(\Lambda) = \mathcal{C}(\Gamma)\). Discarding any trivial factors, we assume without loss of generality that \(|G_j| \ge 2\) for all \(1 \le j \le k\). For finitely generated groups, the condition \(\mathcal{C}(\Lambda) = \mathcal{C}(\Gamma)\) is equivalent to the existence of a topological isomorphism \cite[Theorem~2.5]{BCR16}, \cite[Corollary~3.2.8]{RZ10}
\[
\phi : \widehat{\Lambda} \xrightarrow{\;\sim\;} \widehat{\Gamma}.
\]
Let \(\iota_\Lambda : \Lambda \to \widehat{\Lambda}\) and \(\iota_\Gamma : \Gamma \to \widehat{\Gamma}\) denote the canonical homomorphisms.

Define the canonical epimorphism
\[
\psi : \Gamma = F_r * G_1 * \cdots * G_k \twoheadrightarrow G_1 \times \cdots \times G_k
\]
by mapping \(F_r\) trivially and each \(G_j\) identically onto the \(j\)-th direct factor. Set \(F := \ker(\psi) \triangleleft_f \Gamma\), of finite index \(D := [\Gamma : F] = \prod_{j=1}^k |G_j| \ge 1\) (with the empty product equal to \(1\) when \(k = 0\)).

\begin{lemma}\label{lem:kernel}
The subgroup \(F = \ker(\psi)\) is a free group of finite rank
\begin{equation}\label{eq:rank}
n = 1 + D\left(r - 1 + \sum_{j=1}^k \left(1 - \frac{1}{|G_j|}\right)\right).
\end{equation}
In particular, \(\Gamma\) is residually finite, and \(\iota_\Gamma : \Gamma \hookrightarrow \widehat{\Gamma}\) is injective.
\end{lemma}

\begin{proof}
Realize \(\Gamma\) as the fundamental group of the star-and-rose graph of groups with one central vertex \(v_0\) carrying trivial group \(\{1\}\), \(r\) loop edges at \(v_0\), and \(k\) non-loop edges joining \(v_0\) to leaf vertices \(v_1, \dots, v_k\) carrying vertex groups \(G_1, \dots, G_k\), all edge groups trivial. Let \(T\) be the associated Bass--Serre tree. Every nontrivial vertex stabilizer in \(\Gamma\) is a conjugate of some \(G_j\). Since \(F = \ker(\psi)\) is normal in \(\Gamma\) and \(\psi|_{G_j}\) is injective, \(F\) intersects every conjugate of every \(G_j\) trivially. Thus \(F\) acts freely on \(T\), so \(F \cong \pi_1(F \backslash T)\) is free.

In the finite connected quotient graph \(F \backslash T\), the orbit of \(v_0\) contributes \(D\) vertices, each orbit of \(v_j\) contributes \(D / |G_j|\) vertices (as \(F \cap G_j = \{1\}\)), and each of the \(r + k\) edge orbits contributes \(D\) edges. Hence
\[
n = 1 - |V(F \backslash T)| + |E(F \backslash T)| = 1 - \left(D + \sum_{j=1}^k \frac{D}{|G_j|}\right) + (r + k)D,
\]
which simplifies to \eqref{eq:rank}. Since \(F\) is free (hence residually finite) and of finite index in \(\Gamma\), \(\Gamma\) is residually finite.
\end{proof}

\subsection*{\texorpdfstring{Elementary cases (\(n \in \{0, 1\}\))}{Elementary cases (n = 0, 1)}}

Inspecting the possibilities in \eqref{eq:rank} with \(|G_j| \ge 2\) shows:

\begin{itemize}
\tightlist
\item
  \(n = 0\) if and only if \((r, k) = (0, 0)\) (so \(\Gamma = \{1\}\)) or \((r, k) = (0, 1)\) (so \(\Gamma = G_1\) is finite);
\item
  \(n = 1\) if and only if \((r, k) = (1, 0)\) (so \(\Gamma \cong \mathbb{Z}\)) or \((r, k) = (0, 2)\) with \(|G_1| = |G_2| = 2\) (so \(\Gamma \cong C_2 * C_2 = D_\infty\));
\item
  \(n \ge 2\) in all remaining cases: indeed, if \(r \ge 2\) then \(r - 1 \ge 1\); if \(r = 1, k \ge 1\) then \(D \ge 2\) and \(\sum(1 - 1/|G_j|) \ge \frac{1}{2}\); if \(r = 0, k \ge 3\) then \(D \ge 8\) and \(-1 + \sum(1 - 1/|G_j|) \ge \frac{1}{2}\); and if \(r = 0, k = 2\) with \(\max(|G_1|, |G_2|) \ge 3\), then \(D \ge 6\) and \(1 - 1/|G_1| - 1/|G_2| \ge \frac{1}{6}\), yielding \(n \ge 2\) in every case.
\end{itemize}

\begin{proposition}\label{prop:elementary}
\hyperref[thm:A]{Theorem~A} holds whenever \(n \in \{0, 1\}\).
\end{proposition}

\begin{proof}
If \(n = 0\), \(\Gamma\) is finite, so \(\widehat{\Lambda} \cong \widehat{\Gamma} = \Gamma\) is finite. Since \(\Lambda\) is residually finite, \(\iota_\Lambda : \Lambda \hookrightarrow \widehat{\Lambda}\) is injective with dense image in a finite discrete group, hence \(\Lambda \cong \Gamma\).

If \(\Gamma \cong \mathbb{Z}\), then \(\widehat{\Lambda} \cong \widehat{\mathbb{Z}}\) is abelian, so the residually finite group \(\Lambda \hookrightarrow \widehat{\Lambda}\) is finitely generated abelian with profinite completion \(\widehat{\mathbb{Z}}\), forcing \(\Lambda \cong \mathbb{Z}\).

If \(\Gamma \cong C_2 * C_2 = D_\infty = \mathbb{Z} \rtimes C_2\), let \(Z \triangleleft_f \Gamma\) be the unique index-\(2\) infinite cyclic subgroup. Its closure \(\overline{Z} \triangleleft_o \widehat{\Gamma}\) has index \(2\) and satisfies \(\overline{Z} \cong \widehat{Z} \cong \widehat{\mathbb{Z}}\) \cite[Corollary~2.8]{BCR16}. Setting \(K := \iota_\Lambda^{-1}(\phi^{-1}(\overline{Z})) \triangleleft_f \Lambda\), we have \([\Lambda : K] = 2\) and \(\widehat{K} \cong \overline{K} \cong \widehat{\mathbb{Z}}\) \cite[Corollary~2.9]{BCR16}, whence \(K \cong \mathbb{Z}\) by the previous case. Thus we have a short exact sequence \(1 \to \mathbb{Z} \to \Lambda \to C_2 \to 1\). The conjugation action of \(C_2\) on \(K \cong \mathbb{Z}\) cannot be trivial, for otherwise \(\Lambda\) would be a central extension of the cyclic group \(C_2\), hence abelian, contradicting that \(\widehat{\Lambda} \cong \widehat{D_\infty}\) is non-abelian (as \(D_\infty\) surjects onto \(S_3\)). Thus conjugation by any lift \(t \in \Lambda \setminus K\) acts on \(K \cong \mathbb{Z}\) as inversion (\(t z t^{-1} = z^{-1}\)). Since \(t^2 \in K\) is fixed by conjugation by \(t\) while inversion fixes only \(1 \in K\), we obtain \(t^2 = 1\). Hence the extension splits and \(\Lambda \cong \mathbb{Z} \rtimes C_2 \cong C_2 * C_2 = \Gamma\).
\end{proof}

\subsection*{\texorpdfstring{Virtual freeness in the non-elementary case (\(n \ge 2\))}{Virtual freeness in the non-elementary case (n >= 2)}}

Henceforth assume \(n \ge 2\). Let \(\overline{F} \triangleleft_o \widehat{\Gamma}\) be the closure of \(\iota_\Gamma(F)\) in \(\widehat{\Gamma}\), and set
\[
H := \iota_\Lambda^{-1}\bigl(\phi^{-1}(\overline{F})\bigr) \triangleleft_f \Lambda.
\]

\begin{proposition}\label{prop:vfree}
The normal subgroup \(H \triangleleft_f \Lambda\) has finite index \(D = [\Lambda : H]\) and is free of rank \(n\). In particular, \(\Lambda\) is finitely generated and virtually free.
\end{proposition}

\begin{proof}
By \cite[Corollaries~2.8--2.9]{BCR16}, since \(F \triangleleft_f \Gamma\) has index \(D\), the open normal subgroup \(\phi^{-1}(\overline{F}) \triangleleft_o \widehat{\Lambda}\) has index \(D\), its intersection \(H\) with \(\Lambda\) satisfies \([\Lambda : H] = D\), and \(\widehat{H} \cong \overline{H} = \phi^{-1}(\overline{F}) \cong \overline{F} \cong \widehat{F} \cong \widehat{F_n}\). Because \(\Lambda\) is finitely generated and residually finite and \([\Lambda : H] = D < \infty\), Schreier's lemma implies that \(H\) is finitely generated, and \(H\) inherits residual finiteness from \(\Lambda\). Applying Theorem~\ref{thm:free} to \(H\) yields \(H \cong F_n\).
\end{proof}

\section{A reduced graph of finite groups}\label{sec:graph}

By Proposition~\ref{prop:vfree}, \(\Lambda\) is finitely generated and contains a normal finite-index free subgroup \(H \triangleleft_f \Lambda\) of index \(D\) and finite rank \(n\). Recall that a finite graph of finite groups \((\mathcal{G}, Y)\) is \emph{reduced} if for every non-loop edge \(e \in E(Y)\) with distinct endpoints \(u \neq v\), both attaching maps \(i_0 : G_e \hookrightarrow G_u\) and \(i_1 : G_e \hookrightarrow G_v\) are proper inclusions.

\begin{proposition}[{Karrass--Pietrowski--Solitar, cf. \cite[Theorem~1]{KPS73}}]\label{prop:graph}
There exists a reduced finite graph of finite groups \((\mathcal{G}, Y)\) such that \(\Lambda \cong \pi_1(\mathcal{G}, Y)\).
\end{proposition}

We include a proof from Stallings' ends theorem \cite{S68,S71}: a finitely generated group with more than one end splits nontrivially over a finite subgroup. The proof uses rational Euler characteristics.

\begin{proof}
We establish three preliminary facts for any finitely generated subgroup \(G_0 \le \Lambda\). First, \(G_0 \cap H \triangleleft_f G_0\) is a finite-index normal free subgroup of finite rank \(\operatorname{rk}(G_0 \cap H)\) (by Schreier's lemma and the Nielsen--Schreier theorem), and its index \(d_0 := [G_0 : G_0 \cap H]\) divides \(D = [\Lambda : H]\) because \(G_0 / (G_0 \cap H) \hookrightarrow \Lambda / H\). Define the rational Euler characteristic
\[
\chi(G_0) := \frac{1 - \operatorname{rk}(G_0 \cap H)}{[G_0 : G_0 \cap H]} \in \frac{1}{D}\mathbb{Z}.
\]
(This number does not depend on the choice of \(H\), but we do not need this fact.) If \(G_0\) is finite, then \(G_0 \cap H = \{1\}\) (since \(H\) is torsion-free), so \(|G_0|\) divides \(D\) and \(\chi(G_0) = 1/|G_0| > 0\). If \(G_0\) is infinite, then \(\operatorname{rk}(G_0 \cap H) \ge 1\), so \(D \cdot (-\chi(G_0)) \in \mathbb{Z}_{\ge 0}\) is a nonnegative integer.

Second, suppose \(G_0\) splits over a finite subgroup \(C\) either as an amalgam \(G_0 = A *_C B\) (\(C \subsetneq A\), \(C \subsetneq B\)) or as an HNN extension \(G_0 = A *_C\) with stable letter \(t\) (\(t i_0(c) t^{-1} = i_1(c)\)). Then \(A\) (and \(B\) in the amalgam case) is finitely generated. Indeed, let \(S\) be a finite generating set of \(G_0\). For \(G_0 = A *_C B\), let \(A_0 \le A\) (resp. \(B_0 \le B\)) be generated by \(C\) and all \(A\)-syllables (resp. \(B\)-syllables) in reduced expressions for elements of \(S\); then \(\langle A_0, B_0 \rangle = G_0\), and normal forms in \(A *_C B\) force every element of \(A\) to lie in \(A_0\), so \(A = A_0\) and \(B = B_0\) are finitely generated. For \(G_0 = A *_C\), let \(A_0 \le A\) be generated by \(i_0(C), i_1(C)\), and all \(A\)-syllables occurring in words for \(S\). Then \(\langle A_0, t \rangle = G_0\). For any \(a \in A\), writing \(a\) as a word \(w\) in \(A_0 \cup \{t^{\pm 1}\}\) with minimal number of \(t^{\pm 1}\)-letters, if any \(t^{\pm 1}\) occurred then Britton's lemma applied to \(a^{-1} w = 1\) would exhibit a pinch \(t a_1 t^{-1}\) (\(a_1 \in i_0(C)\)) or \(t^{-1} a_2 t\) (\(a_2 \in i_1(C)\)); replacing this pinch by \(i_1(i_0^{-1}(a_1)) \in A_0\) or \(i_0(i_1^{-1}(a_2)) \in A_0\) reduces the number of \(t^{\pm 1}\)-letters while staying in \(A_0\). Hence \(a \in A_0\), and \(A = A_0\) is finitely generated.

Third, in any such splitting over a finite subgroup \(C\), the Euler characteristic satisfies
\begin{equation}\label{eq:euler}
\chi(A *_C B) = \chi(A) + \chi(B) - \frac{1}{|C|}, \qquad \chi(A *_C) = \chi(A) - \frac{1}{|C|}.
\end{equation}
Indeed, set \(H_0 := G_0 \cap H \triangleleft_f G_0\) of index \(d_0\) and let \(T'\) be the Bass--Serre tree of the splitting. Because \(H_0\) is torsion-free and \(C\) is finite, \(H_0\) acts on \(T'\) with trivial edge stabilizers. In the finite connected quotient graph \(X = H_0 \backslash T'\), there are \(|E(X)| = d_0 / |C|\) edges, \(V_A = d_0 / [A : A \cap H_0]\) vertices of type \(A\) (each with \(H_0\)-stabilizer isomorphic to \(A \cap H_0\), free of rank \(r_A\)), and in the amalgam case \(V_B = d_0 / [B : B \cap H_0]\) vertices of type \(B\) (with rank \(r_B\)). By the Kurosh tree decomposition (Section~\ref{sec:intro}),
\[
\operatorname{rk}(H_0) = \beta_1(X) + V_A r_A + V_B r_B = (1 - V_A - V_B + |E(X)|) + V_A r_A + V_B r_B
\]
in the amalgam case, so \(1 - \operatorname{rk}(H_0) = V_A(1 - r_A) + V_B(1 - r_B) - |E(X)|\); dividing by \(d_0\) yields the first identity of \eqref{eq:euler}, and omitting the \(B\)-terms yields the second.

Now consider finite graphs of groups \((\mathcal{G}, Y)\) with \(\Lambda \cong \pi_1(\mathcal{G}, Y)\), all edge groups finite, and all vertex groups finitely generated subgroups of \(\Lambda\) (starting with the single-vertex graph with vertex group \(\Lambda\)). Define the lexicographic complexity
\[
\Phi(\mathcal{G}, Y) := \left(\sum_{\substack{v \in V(Y) \\ |G_v| = \infty}} D \cdot (-\chi(G_v)), \;\; \#\{v \in V(Y) : |G_v| = \infty\}\right) \in \mathbb{Z}_{\ge 0} \times \mathbb{Z}_{\ge 0}.
\]
If \((\mathcal{G}, Y)\) has an infinite vertex group \(G_v\), then \(G_v \cap H\) is a nontrivial finitely generated free group of finite index in \(G_v\), so \(G_v\) is quasi-isometric to \(F_m\) (\(m \ge 1\)) and therefore has \(2\) or \(\infty\) ends (in particular, more than one end). By Stallings' ends theorem \cite{S68,S71}, \(G_v\) splits nontrivially over a finite subgroup \(C\) as either \(G_v = A *_C B\) (\(C \subsetneq A, B\)) or \(G_v = A *_C\).

Every edge \(e\) of \(Y\) incident to \(v\) has a \emph{finite} edge group \(i_e(G_e) \le G_v\). Any finite group acting without inversions on the Bass--Serre tree \(T_v\) of the splitting of \(G_v\) fixes a vertex (the center of the finite subtree spanned by any orbit, or an endpoint of the central edge if the center is the midpoint of an edge), so \(i_e(G_e)\) is conjugate in \(G_v\) into \(A\) or \(B\). Modifying an attaching map at \(v\) by an inner automorphism of \(G_v\) does not alter the isomorphism type of \(\pi_1(\mathcal{G}, Y)\), so we may refine \((\mathcal{G}, Y)\) by replacing \(v\) with the splitting edge \(A -_C B\) (or loop \(A\) with edge group \(C\)) and reattaching each incident edge to whichever of \(A, B\) contains its conjugate. All edge groups remain finite and all vertex groups remain finitely generated.

We check that \(\Phi\) strictly decreases lexicographically in all five cases:

\begin{itemize}
\tightlist
\item
  \emph{Amalgam \(G_v = A *_C B\) with \(A, B\) both infinite:} by \eqref{eq:euler}, \(D(-\chi(A)) + D(-\chi(B)) = D(-\chi(G_v)) - D/|C| \le D(-\chi(G_v)) - 1\) (since \(|C| \mid D\)), so the first coordinate strictly decreases.
\item
  \emph{Amalgam \(G_v = A *_C B\) with \(A\) infinite and \(B\) finite:} since \(C \subsetneq B\) and \(|B| \mid D\), the integer \((D/|B|)(|B|/|C| - 1) = D/|C| - D/|B|\) is at least \(1\). By \eqref{eq:euler}, \(D(-\chi(A)) = D(-\chi(G_v)) - (D/|C| - D/|B|) \le D(-\chi(G_v)) - 1\), so the first coordinate strictly decreases.
\item
  \emph{Amalgam \(G_v = A *_C B\) with \(A, B\) both finite:} \(D(-\chi(G_v)) \ge 0\) is removed from the first sum (so the first coordinate does not increase) and the number of infinite vertices decreases by \(1\).
\item
  \emph{HNN \(G_v = A *_C\) with \(A\) infinite:} by \eqref{eq:euler}, \(D(-\chi(A)) = D(-\chi(G_v)) - D/|C| \le D(-\chi(G_v)) - 1\), so the first coordinate strictly decreases.
\item
  \emph{HNN \(G_v = A *_C\) with \(A\) finite:} \(D(-\chi(G_v)) \ge 0\) is removed from the first sum and the number of infinite vertices decreases by \(1\).
\end{itemize}

Since \(\mathbb{Z}_{\ge 0} \times \mathbb{Z}_{\ge 0}\) is well-ordered, this refinement terminates in finitely many steps at a finite graph of \emph{finite} groups with \(\Lambda \cong \pi_1(\mathcal{G}, Y)\). Finally, as long as there exists a non-loop edge \(e\) connecting distinct vertices \(u \neq v\) for which one attaching map (say \(i_0 : G_e \to G_u\)) is an isomorphism, collapse \(e\) by identifying \(u\) with \(v\), retaining vertex group \(G_v\), and composing any other edges formerly incident to \(u\) with \(i_1 \circ i_0^{-1} : G_u \to G_v\). Each collapse preserves \(\pi_1(\mathcal{G}, Y)\) and strictly decreases \(|V(Y)|\), terminating at a reduced finite graph of finite groups.
\end{proof}

\section{Profinite free products and the proofs of the main results}\label{sec:proofs}

We first identify the profinite completion of \(\Gamma = F_r * G_1 * \cdots * G_k\) and establish its finite-subgroup conjugacy and malnormality properties.

\begin{lemma}\label{lem:completion}
The natural continuous homomorphism induces a topological isomorphism
\begin{equation}\label{eq:completion}
\widehat{F}_r \amalg G_1 \amalg \cdots \amalg G_k \xrightarrow{\;\sim\;} \widehat{\Gamma},
\end{equation}
where \(\amalg\) denotes the free product in the category of profinite groups.
\end{lemma}

\begin{proof}
For any finite group \(Q\), a homomorphism \(\Gamma = F_r * G_1 * \cdots * G_k \to Q\) is uniquely determined by a tuple of homomorphisms \((F_r \to Q, G_1 \to Q, \dots, G_k \to Q)\), which by the universal property of profinite completions corresponds bijectively to a tuple of continuous homomorphisms \((\widehat{F}_r \to Q, G_1 \to Q, \dots, G_k \to Q)\), hence by the universal property of the profinite coproduct to a continuous homomorphism \(\widehat{F}_r \amalg G_1 \amalg \cdots \amalg G_k \to Q\). Passing to inverse limits over finite quotients shows that \(\widehat{\Gamma}\) and \(\widehat{F}_r \amalg G_1 \amalg \cdots \amalg G_k\) have the same continuous homomorphisms to every profinite group \(P\), naturally in \(P\), so \eqref{eq:completion} is an isomorphism by Yoneda's lemma.
\end{proof}

Identifying each \(G_j\) with its image under \(\iota_\Gamma : \Gamma \hookrightarrow \widehat{\Gamma}\), we now describe the finite subgroups of \(\widehat{\Gamma}\). The next proposition goes back to Herfort and Ribes \cite[Theorems~A and B']{HR85}. We deduce part (1) from \cite[Theorem~2.18]{BCR16}, and we prove parts (2) and (3) directly.

\begin{proposition}\label{prop:finite}
In \(\widehat{\Gamma} \cong \widehat{F}_r \amalg G_1 \amalg \cdots \amalg G_k\) (with \(|G_j| \ge 2\) for \(1 \le j \le k\)):

\begin{enumerate}
\tightlist
\item
  Every nontrivial finite subgroup \(K \le \widehat{\Gamma}\) is conjugate in \(\widehat{\Gamma}\) to a subgroup of \(G_j\) for some \(1 \le j \le k\).
\item
  For all \(1 \le i, j \le k\) and all \(g \in \widehat{\Gamma}\), if \(G_i \cap g G_j g^{-1} \neq \{1\}\), then \(i = j\) and \(g \in G_i\).
\item
  Every nontrivial finite subgroup \(K \le \widehat{\Gamma}\) is contained in a unique conjugate \(g G_j g^{-1}\) (\(1 \le j \le k\)), and the conjugacy classes of maximal nontrivial finite subgroups of \(\widehat{\Gamma}\) are represented bijectively by \(G_1, \dots, G_k\) (in particular, this collection is empty when \(k = 0\)).
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(1)} Let \(k \ge 1\) and \(\Gamma_{k-1} = F_r * G_1 * \cdots * G_{k-1}\). By \eqref{eq:completion}, applied to \(\Gamma\) and to \(\Gamma_{k-1}\), we have \(\widehat{\Gamma} \cong \widehat{\Gamma}_{k-1} \amalg G_k\). Hence every finite subgroup of \(\widehat{\Gamma}\) is conjugate to a subgroup of \(\widehat{\Gamma}_{k-1}\) or of \(G_k\), by \cite[Theorem~2.18]{BCR16} with trivial amalgamated subgroup. By induction on \(k\), every finite subgroup \(K \le \widehat{\Gamma}\) is conjugate in \(\widehat{\Gamma}\) to a subgroup of \(\widehat{F}_r\) or of some \(G_j\) (\(1 \le j \le k\)). Since \(F_r\) is residually finite, good \cite[Section~2.4]{BCR16}, and of cohomological dimension at most \(1\), its completion \(\widehat{F}_r\) is torsion-free \cite[Corollary~2.16]{BCR16}. Hence every nontrivial finite subgroup \(K \le \widehat{\Gamma}\) must be conjugate into some \(G_j\) (\(1 \le j \le k\)); in particular, when \(k = 0\), \(\widehat{\Gamma} = \widehat{F}_r\) contains no nontrivial finite subgroup.

\emph{(2)} Suppose \(1 \neq x \in G_i \cap g G_j g^{-1}\), so \(x = g y g^{-1}\) for some \(y \in G_j \setminus \{1\}\).

First, the epimorphism \(\psi : \Gamma \to G_1 \times \cdots \times G_k\) of Section~\ref{sec:kernel} extends continuously to \(\widehat{\psi} : \widehat{\Gamma} \to G_1 \times \cdots \times G_k\). Since \(\psi|_{G_m}\) is injective and the \(j\)-th direct factor is normal in \(G_1 \times \cdots \times G_k\), \(\widehat{\psi}(x)\) is a nontrivial element of the \(i\)-th direct factor while \(\widehat{\psi}(g y g^{-1}) = \widehat{\psi}(g)\widehat{\psi}(y)\widehat{\psi}(g)^{-1}\) lies in the \(j\)-th direct factor. Since distinct direct factors intersect trivially, \(i = j\).

Second, suppose for contradiction that \(i = j\) and \(g \notin G_i\). Since \(G_i\) is finite and \(\widehat{\Gamma}\) is Hausdorff, for each \(h \in G_i\) we have \(g h^{-1} \neq 1\) and may pick an open normal subgroup \(V_h \triangleleft_o \widehat{\Gamma}\) not containing \(g h^{-1}\). Setting \(V := \bigcap_{h \in G_i} V_h \triangleleft_o \widehat{\Gamma}\) gives an open normal subgroup with \(g \notin V G_i\). Let \(R := \iota_\Gamma^{-1}(V G_i) \le_f \Gamma\). Because \(V G_i\) is open in \(\widehat{\Gamma}\) and \(\iota_\Gamma(\Gamma)\) is dense, \(R\) has finite index in \(\Gamma\), contains \(G_i\), and its closure in \(\widehat{\Gamma}\) is \(\overline{R} = V G_i\).

By density of \(\iota_\Gamma(\Gamma)\) in \(\widehat{\Gamma}\), pick \(\gamma \in \Gamma\) with \(\iota_\Gamma(\gamma) \in V g\), and write \(g = u \iota_\Gamma(\gamma)\) with \(u \in V\). Note two facts:

\begin{itemize}
\tightlist
\item
  \(\gamma \notin R\): if \(\gamma \in R\), then \(\iota_\Gamma(\gamma) \in V G_i\) and hence \(g = u \iota_\Gamma(\gamma) \in V \cdot V G_i = V G_i\), contradiction.
\item
  \(\gamma y \gamma^{-1} \in R\): from \(x = g y g^{-1} = u (\iota_\Gamma(\gamma y \gamma^{-1})) u^{-1}\) we get \(\iota_\Gamma(\gamma y \gamma^{-1}) = u^{-1} x u \in V G_i\) (as \(u \in V \le V G_i\) and \(x \in G_i \le V G_i\)), whence \(\gamma y \gamma^{-1} \in \iota_\Gamma^{-1}(V G_i) = R\).
\end{itemize}

Consider the action without inversions of \(R \le \Gamma\) on the Bass--Serre tree \(T\) of the star-and-rose free-product splitting of \(\Gamma = F_r * G_1 * \cdots * G_k\) from Lemma~\ref{lem:kernel}, where all edge stabilizers are trivial. Let \(v_i \in T\) be the lift of the leaf vertex carrying \(G_i\) that has \(\operatorname{Stab}_\Gamma(v_i) = G_i\) (hence \(\operatorname{Stab}_R(v_i) = R \cap G_i = G_i\)). Choose a maximal spanning tree of the quotient graph \(R \backslash T\) and lift it to a subtree \(\widetilde{T}_R \subset T\) rooted at the vertex \(v_i\). By the Kurosh tree decomposition (Section~\ref{sec:intro}), we obtain a free-product decomposition
\[
R = G_i * R_0,
\]
where \(R_0\) is the free product of the free group on the non-tree edge transporters together with the \(R\)-stabilizers of all vertices of \(\widetilde{T}_R\) other than \(v_i\). Because \(\gamma \notin R = R G_i\), the vertex \(\gamma v_i\) does not lie in the \(R\)-orbit of \(v_i\) (if \(\rho \gamma v_i = v_i\) for some \(\rho \in R\), then \(\rho \gamma \in G_i\), giving \(\gamma \in R G_i = R\)). Thus the unique vertex \(w \in \widetilde{T}_R\) in the \(R\)-orbit of \(\gamma v_i\) satisfies \(w \neq v_i\); writing \(w = r_0 \gamma v_i\) with \(r_0 \in R\), we have
\[
r_0 (R \cap \gamma G_i \gamma^{-1}) r_0^{-1} = \operatorname{Stab}_R(r_0 \gamma v_i) = \operatorname{Stab}_R(w) \le R_0,
\]
so \(R \cap \gamma G_i \gamma^{-1} \le r_0^{-1} R_0 r_0\). Define the retraction \(\pi : R = G_i * R_0 \to G_i\) to be the identity on \(G_i\) and trivial on \(R_0\). Since \(\ker(\pi) \triangleleft R\) contains \(R_0\), it also contains \(r_0^{-1} R_0 r_0\), and in particular \(\pi(\gamma y \gamma^{-1}) = 1\). Because \(G_i\) is finite and \([\Gamma : R] < \infty\), \(\ker(\pi)\) has finite index in \(\Gamma\), so \(\pi\) extends continuously to a homomorphism \(\widehat{\pi} : V G_i = \overline{R} \to G_i\) (explicitly, taking a finite-index normal subgroup \(N_0 \triangleleft_f \Gamma\) inside \(\ker(\pi)\), \(\pi\) factors through \(R / (R \cap N_0) \cong \overline{R} / (\overline{R} \cap \overline{N_0})\)).

Applying \(\widehat{\pi}\) to the equality \(u^{-1} x u = \iota_\Gamma(\gamma y \gamma^{-1})\) inside \(V G_i\) yields
\[
1 = \pi(\gamma y \gamma^{-1}) = \widehat{\pi}\bigl(\iota_\Gamma(\gamma y \gamma^{-1})\bigr) = \widehat{\pi}(u^{-1} x u) = \widehat{\pi}(u)^{-1} x \widehat{\pi}(u) \neq 1
\]
(since \(x \in G_i \setminus \{1\}\) and \(\widehat{\pi}|_{G_i} = \mathrm{id}_{G_i}\)), a contradiction. Hence \(g \in G_i\).

\emph{(3)} If a nontrivial finite subgroup \(K \le \widehat{\Gamma}\) satisfies \(K \le g G_i g^{-1}\) and \(K \le h G_j h^{-1}\), then \(\{1\} \neq g^{-1} K g \le G_i \cap (g^{-1} h) G_j (g^{-1} h)^{-1}\). By (2), \(i = j\) and \(g^{-1} h \in G_i\), so \(h G_j = g G_i\) and \(h G_j h^{-1} = g G_i g^{-1}\). In particular, no \(G_i\) is contained in a conjugate of \(G_j\) for \(i \neq j\) (and cannot be properly contained in a conjugate of \(G_i\) by cardinality), so by (1) the maximal nontrivial finite subgroups of \(\widehat{\Gamma}\) are precisely the conjugates \(g G_j g^{-1}\) (\(1 \le j \le k\)), with \(G_1, \dots, G_k\) pairwise non-conjugate (and the collection is empty when \(k = 0\), as \(\widehat{F}_r\) is torsion-free).
\end{proof}

We now complete the proofs of \hyperref[thm:A]{Theorem~A} and \hyperref[cor:B]{Corollary~B}.

\begin{proof}[{Proof of Theorem~A}]
The elementary cases \(n \in \{0, 1\}\) were established in Proposition~\ref{prop:elementary}, so assume \(n \ge 2\). If \(k = 0\), then \(D = 1\) and \(n = r\), so \(H = \Lambda\) and Proposition~\ref{prop:vfree} gives \(\Lambda \cong F_r = \Gamma\). Hence we may also assume \(k \ge 1\). By Propositions~\ref{prop:vfree} and \ref{prop:graph}, \(\Lambda \cong \pi_1(\mathcal{G}, Y)\) for a reduced finite graph of finite groups \((\mathcal{G}, Y)\). Because \(\Lambda\) is residually finite, the composite
\[
\tau := \phi \circ \iota_\Lambda : \Lambda \hookrightarrow \widehat{\Gamma}
\]
is an injective homomorphism.

\emph{Step 1: Every edge group \(G_e\) (\(e \in E(Y)\)) is trivial.}

Suppose first that \(e \in E(Y)\) is a non-loop edge with distinct endpoints \(u \neq v\), and assume for contradiction that \(G_e \neq \{1\}\). Since \(\{e\}\) is acyclic, extend \(\{e\}\) to a maximal spanning tree \(T_0 \subseteq Y\). In \(\Lambda = \pi_1(\mathcal{G}, Y, T_0)\) we have \(t_e = 1\), so \(i_0(x) = i_1(x)\) for all \(x \in G_e\). By Proposition~\ref{prop:finite}(1), the nontrivial finite subgroups \(\tau(G_u)\) and \(\tau(G_v)\) of \(\widehat{\Gamma}\) lie in conjugates \(g_u G_i g_u^{-1}\) and \(g_v G_j g_v^{-1}\) for some \(1 \le i, j \le k\) and \(g_u, g_v \in \widehat{\Gamma}\). Since \(K := \tau(i_0(G_e)) = \tau(i_1(G_e))\) is a nontrivial finite subgroup contained in both \(g_u G_i g_u^{-1}\) and \(g_v G_j g_v^{-1}\), Proposition~\ref{prop:finite}(3) forces \(g_u G_i g_u^{-1} = g_v G_j g_v^{-1}\). Hence \(\tau(\langle G_u, G_v \rangle) \le g_u G_i g_u^{-1}\) is finite, and injectivity of \(\tau\) implies that \(\langle G_u, G_v \rangle \le \Lambda\) is finite. On the other hand, because \((\mathcal{G}, Y)\) is reduced, both \(i_0(G_e) \subsetneq G_u\) and \(i_1(G_e) \subsetneq G_v\) are proper inclusions. Pick \(a \in G_u \setminus i_0(G_e)\) and \(b \in G_v \setminus i_1(G_e)\), and let \(\tilde{e} = [\tilde{u}, \tilde{v}]\) be a lift of \(e\) in the Bass--Serre tree \(T_\Lambda\) of \((\mathcal{G}, Y)\) with \(\operatorname{Stab}(\tilde{u}) = G_u\), \(\operatorname{Stab}(\tilde{v}) = G_v\), and \(\operatorname{Stab}(\tilde{e}) = i_0(G_e) = i_1(G_e)\). Then \(a\tilde{e} \neq \tilde{e}\) at \(\tilde{u}\) and \(b\tilde{e} \neq \tilde{e}\) at \(\tilde{v}\), so the edge sequence \(\tilde{e}, a\tilde{e}, ab\tilde{e}, aba\tilde{e}, \dots\) has no backtracking and \((ab)^m \tilde{v}\) lies at distance \(2m\) from \(\tilde{v}\) for all \(m \ge 1\). Thus \(ab \in \langle G_u, G_v \rangle\) has infinite order, a contradiction. Hence \(G_e = \{1\}\) for every non-loop edge \(e\).

Suppose next that \(e \in E(Y)\) is a loop edge at a vertex \(u = v\), and assume for contradiction that \(G_e \neq \{1\}\). Fix any maximal spanning tree \(T_0 \subseteq Y\) (so \(e \notin E(T_0)\)), with stable letter \(t_e \in \Lambda\) satisfying \(t_e i_0(x) t_e^{-1} = i_1(x)\) for all \(x \in G_e\). By Proposition~\ref{prop:finite}(1), choose \(1 \le i \le k\) and \(g_u \in \widehat{\Gamma}\) with the nontrivial finite subgroup \(\tau(G_u)\) contained in \(g_u G_i g_u^{-1}\). Then the nontrivial finite subgroup \(\tau(i_1(G_e))\) lies in both \(\tau(G_u) \le g_u G_i g_u^{-1}\) and \(\tau(t_e) \tau(G_u) \tau(t_e)^{-1} \le (\tau(t_e) g_u) G_i (\tau(t_e) g_u)^{-1}\), so \(G_i \cap (g_u^{-1}\tau(t_e) g_u) G_i (g_u^{-1}\tau(t_e) g_u)^{-1} \neq \{1\}\). By Proposition~\ref{prop:finite}(2)--(3), \(g_u^{-1}\tau(t_e) g_u \in G_i\), whence \(\tau(t_e) \in g_u G_i g_u^{-1}\) has finite order. Since \(\tau\) is injective, \(t_e\) has finite order in \(\Lambda\). Yet the canonical epimorphism \(\pi_1(\mathcal{G}, Y, T_0) \twoheadrightarrow \pi_1(Y, T_0) \cong F_{|E(Y) \setminus E(T_0)|}\) obtained by killing all vertex groups maps \(t_e\) to a free generator, which has infinite order, a contradiction. Hence \(G_e = \{1\}\) for every loop edge \(e\) as well.

\emph{Step 2: Identification of \(\Lambda\) with \(\Gamma\).}

Since every edge group of \((\mathcal{G}, Y)\) is trivial, the presentation of \(\Lambda = \pi_1(\mathcal{G}, Y, T_0)\) exhibits an isomorphism
\[
\Lambda \cong F_{r'} * H_1 * \cdots * H_s,
\]
where \(r' = |E(Y) \setminus E(T_0)| = \beta_1(Y) \ge 0\) and \(H_1, \dots, H_s\) (\(s \ge 0\)) are the nontrivial vertex groups of \((\mathcal{G}, Y)\) (each finite of order \(\ge 2\)).

Because \(\Gamma^{\mathrm{ab}} \cong \mathbb{Z}^r \oplus \bigoplus_{j=1}^k G_j^{\mathrm{ab}}\) and \(\Lambda^{\mathrm{ab}} \cong \mathbb{Z}^{r'} \oplus \bigoplus_{\ell=1}^s H_\ell^{\mathrm{ab}}\) with finite torsion summands, we have \(b_1(\Gamma) = r\) and \(b_1(\Lambda) = r'\). By \cite[Corollary~2.11]{BCR16} (since \(\widehat{\Lambda} \cong \widehat{\Gamma}\) induces an isomorphism of abelianizations \(\widehat{\Lambda^{\mathrm{ab}}} \cong \widehat{\Gamma^{\mathrm{ab}}}\)), we obtain
\[
r' = b_1(\Lambda) = b_1(\Gamma) = r.
\]
Finally, applying Proposition~\ref{prop:finite}(3) to both \(\widehat{\Gamma} \cong \widehat{F}_r \amalg G_1 \amalg \cdots \amalg G_k\) and \(\widehat{\Lambda} \cong \widehat{F}_{r'} \amalg H_1 \amalg \cdots \amalg H_s\), the conjugacy classes of maximal nontrivial finite subgroups of \(\widehat{\Gamma}\) are represented bijectively by \(G_1, \dots, G_k\), and those of \(\widehat{\Lambda}\) are represented bijectively by \(H_1, \dots, H_s\) (both sets being empty if and only if \(k = s = 0\)). Because \(\phi : \widehat{\Lambda} \xrightarrow{\sim} \widehat{\Gamma}\) is a group isomorphism, it induces a bijection between these sets of conjugacy classes preserving isomorphism types of representatives. Hence \(s = k\), and there exists a permutation \(\sigma \in S_k\) such that \(H_\ell \cong G_{\sigma(\ell)}\) for every \(1 \le \ell \le k\). Consequently,
\[
\Lambda \cong F_{r'} * H_1 * \cdots * H_s \cong F_r * G_1 * \cdots * G_k = \Gamma. \qedhere
\]
\end{proof}

\begin{proof}[{Proof of Corollary~B}]
Let \(\Gamma \subset \mathrm{PSL}(2, \mathbb{R})\) be any finitely generated non-cocompact Fuchsian group. If \(\Gamma\) is elementary (virtually cyclic), then \(\Gamma\) is either finite cyclic \(C_m\), infinite cyclic \(\mathbb{Z}\), or infinite dihedral \(D_\infty \cong C_2 * C_2\), all of the form \(F_r * G_1 * \cdots * G_k\). If \(\Gamma\) is non-elementary and non-cocompact, then \(\Gamma\) is isomorphic to a free product of finitely many cyclic groups \cite[Section~5]{BCR16} (explicitly, in the standard presentation with \(g \ge 0\) handles, \(k \ge 0\) elliptic periods \(m_1, \dots, m_k\), and \(t \ge 1\) cusps or funnels, eliminating one boundary generator \(p_t\) from the single relation \(\prod_{j=1}^g [a_j, b_j] \prod_{i=1}^k x_i \prod_{\ell=1}^t p_\ell = 1\) yields \(\Gamma \cong F_{2g + t - 1} * C_{m_1} * \cdots * C_{m_k}\)). Applying \hyperref[thm:A]{Theorem~A} gives absolute profinite rigidity of \(\Gamma\).
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{BMRS21}

\bibitem[Bau74]{Bau74} G. Baumslag, \emph{Residually finite groups with the same finite images}, Compositio Math. \textbf{29} (1974), 249--252.

\bibitem[BCR16]{BCR16} M. R. Bridson, M. D. E. Conder, and A. W. Reid, \emph{Determining Fuchsian groups by their finite quotients}, Israel J. Math. \textbf{214} (2016), no. 1, 1--41. We use the numbering of arXiv:1401.3645v2.

\bibitem[BMRS21]{BMRS21} M. R. Bridson, D. B. McReynolds, A. W. Reid, and R. Spitler, \emph{On the profinite rigidity of triangle groups}, Bull. Lond. Math. Soc. \textbf{53} (2021), no. 6, 1849--1862.

\bibitem[BPZ23]{BPZ23} V. R. de Bessa, A. L. P. Porto, and P. A. Zalesskii, \emph{The profinite completion of accessible groups}, Monatsh. Math. \textbf{202} (2023), no. 2, 217--227, arXiv:2208.12985.

\bibitem[Goe26]{Goe26} D. Goel, \emph{Remeslennikov's (1976) conjecture proved; finite quotients uniquely identify free groups}, preprint (2026), \url{https://doi.org/10.5281/zenodo.25317712}

\bibitem[GZ11]{GZ11} F. Grunewald and P. A. Zalesskii, \emph{Genus for groups}, J. Algebra \textbf{326} (2011), no. 1, 130--168.

\bibitem[HR85]{HR85} W. N. Herfort and L. Ribes, \emph{Torsion elements and centralizers in free products of profinite groups}, J. Reine Angew. Math. \textbf{358} (1985), 155--161.

\bibitem[KPS73]{KPS73} A. Karrass, A. Pietrowski, and D. Solitar, \emph{Finite and infinite cyclic extensions of free groups}, J. Austral. Math. Soc. \textbf{16} (1973), no. 4, 458--466.

\bibitem[Kou26]{Kou26} E. I. Khukhro and V. D. Mazurov (eds.), \emph{Unsolved Problems in Group Theory. The Kourovka Notebook}, no. 21, Novosibirsk, 2026.

\bibitem[RZ10]{RZ10} L. Ribes and P. A. Zalesskii, \emph{Profinite Groups}, 2nd ed., Ergebnisse der Mathematik und ihrer Grenzgebiete (3) \textbf{40}, Springer, Berlin, 2010.

\bibitem[S68]{S68} J. R. Stallings, \emph{On torsion-free groups with infinitely many ends}, Ann. of Math. (2) \textbf{88} (1968), no. 2, 312--334.

\bibitem[S71]{S71} J. R. Stallings, \emph{Group Theory and Three-Dimensional Manifolds}, Yale Mathematical Monographs \textbf{4}, Yale University Press, New Haven, 1971.

\bibitem[Ser80]{Ser80} J.-P. Serre, \emph{Trees}, Springer, Berlin, 1980.

\end{thebibliography}
\end{document}